\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{R}
\newcommand{\RTI}{R^{\mathrm{TI}}}
\newcommand{\col}{\chi}
\newcommand{\lam}{\lambda}
\title{A translation-invariant four-color\\stepping-up construction}
\author{Ryan Alweiss}
\date{November 3, 2026 \quad{\small (references updated December 12, 2026)}}
\hypersetup{pdftitle={A translation-invariant four-color stepping-up construction},
 pdfauthor={Ryan Alweiss}}
\begin{document}
\maketitle
\begin{center}
\small Informal note.
\end{center}

\begin{abstract}
We record a coloring of triples of integers that depends only on the two
consecutive gaps and gives the classical four-color stepping-up lower bound.
More generally, a $q$-coloring of pairs on $M$ vertices without a monochromatic
$(k-1)$-set yields a translation-invariant $2q$-coloring of triples on $2^M$
vertices without a monochromatic $k$-set. The proof uses comparison of gaps
and dyadic logarithms of distances. No claim of novelty is made.
\end{abstract}

\section{Statement}
Write $[N]=\{1,\ldots,N\}$, and let $\R_r(k;c)$ be the least $N$ such that
every map $\binom{[N]}r\to[c]$ has a monochromatic $k$-set. A coloring of
triples is \emph{translation invariant} if
\[
 \col(x+t,y+t,z+t)=\col(x,y,z)
\]
whenever both triples lie in $[N]$. Equivalently, for $x<y<z$ its color
depends only on $(y-x,z-y)$. Translations here are ordinary integer
translations, not translations modulo $N$.
Let $\RTI_3(k;c)$ be the analogous Ramsey number with the quantifier
restricted to translation-invariant colorings.

\begin{theorem}\label{thm:main}
For every $k\geq 3$ and $q\geq 1$,
\[
 2^{\R_2(k-1;q)-1}<\RTI_3(k;2q)\leq \R_3(k;2q).
\]
\end{theorem}

In particular, since $\R_2(k-1;2)=\R_2(k-1,k-1)$ in the usual two-color
notation, we obtain
\[
 \RTI_3(k;4)>2^{\R_2(k-1,k-1)-1}.
\]
This is the classical four-color stepping-up lower bound of
Erd\H{o}s and Hajnal for unrestricted triple colorings, as described
by Conlon, Fox, and Sudakov~\cite[Section~4, p.~257]{CFS2010}.
Together with the usual graph Ramsey lower bound and hypergraph Ramsey
upper bound, this gives
\[
 \RTI_3(k;4)=2^{\,2^{\Theta(k)}}.
\]

\section{Construction and proof}
Put $M=\R_2(k-1;q)-1$ and choose
\[
 \phi:\binom{\{0,\ldots,M-1\}}2\longrightarrow[q]
\]
with no monochromatic $(k-1)$-set. For a positive integer $d$, write
$\lam(d)=\lfloor\log_2 d\rfloor$.
For $1\leq x<y<z\leq 2^M$, set $u=y-x$, $v=z-y$, and define
\begin{equation}\label{eq:color}
 \col(x,y,z)=
 \left(
 \mathbf{1}_{\{u<v\}},
 \ \phi\bigl(\{\lam(\min\{u,v\}),\lam(u+v)\}\bigr)
 \right).
\end{equation}
This uses at most $2q$ colors and is translation invariant. It is
well defined: since $u+v\geq 2\min\{u,v\}$ and $u+v\leq 2^M-1$,
\[
 0\leq\lam(\min\{u,v\})<\lam(u+v)\leq M-1.
\]

Suppose, for a contradiction, that $a_1<\cdots<a_k$ is monochromatic,
with constant first component $\varepsilon$ and second component $b$.

\medskip
\noindent\textbf{Case $\varepsilon=1$.}
Anchor at $a_1$ and set $d_i=a_i-a_1$ for $2\leq i\leq k$.
For every $2\leq i<j\leq k$, the color of $(a_1,a_i,a_j)$ implies
\[
 a_i-a_1<a_j-a_i,\qquad\text{hence}\qquad d_j>2d_i.
\]
Thus the $k-1$ labels $\lam(d_2),\ldots,\lam(d_k)$ are distinct.
In this triple the smaller gap is $d_i$ and the total span is $d_j$,
so~\eqref{eq:color} gives
\[
 \phi\bigl(\{\lam(d_i),\lam(d_j)\}\bigr)=b
 \quad(2\leq i<j\leq k).
\]
These labels form a monochromatic $(k-1)$-set for $\phi$, a contradiction.

\medskip
\noindent\textbf{Case $\varepsilon=0$.}
Anchor at $a_k$ and set $e_i=a_k-a_i$ for $1\leq i\leq k-1$.
For every $1\leq i<j\leq k-1$, the color of $(a_i,a_j,a_k)$ implies
\[
 a_j-a_i\geq a_k-a_j,\qquad\text{hence}\qquad e_i\geq 2e_j.
\]
Again the $k-1$ labels $\lam(e_1),\ldots,\lam(e_{k-1})$ are distinct.
The smaller gap is $e_j$ and the total span is $e_i$, so
\[
 \phi\bigl(\{\lam(e_i),\lam(e_j)\}\bigr)=b
 \quad(1\leq i<j\leq k-1),
\]
the same contradiction. Equality of the two gaps causes no difficulty,
since $\lam(2d)=\lam(d)+1$.

Consequently~\eqref{eq:color} has no monochromatic $k$-set on $[2^M]$.
This proves the strict lower bound in Theorem~\ref{thm:main}.
The upper comparison follows by restricting the class of allowed
colorings. \hfill$\square$

\section{Relation to the usual construction}
The first component of~\eqref{eq:color} forces a monochromatic set to
have a strong spacing property: all its triples satisfy either
\[
 a_t-a_s>a_s-a_r\quad(r<s<t),
\]
or the reverse weak inequality. In the first case, distances from the
left endpoint more than double; in the second, distances from the
right endpoint at least double in reverse order. Dyadic logarithms
then give distinct vertices of the base graph.

The standard four-color stepping-up construction instead uses the
highest differing binary coordinate $\delta(x,y)$, together with the
ordering of two such coordinates. With bit positions numbered from
zero,
\[
 (\delta(0,1),\delta(1,2))=(0,1),\qquad
 (\delta(1,2),\delta(2,3))=(1,0).
\]
Thus an integer translation can change its direction component.
Formula~\eqref{eq:color} avoids this dependence on the position of the
binary boundaries.

Conlon, Fox, and Sudakov~\cite[Sections~5.4--5.5]{CFS2013} color pairs
by the parity of a logarithmic distance and, separately, triples by
comparing consecutive gaps. Conlon, Fox, Pach, Sudakov, and
Suk~\cite[Sections~3.1 and~3.4]{CFPSS} use the same endpoint doubling
argument for triples up to reflection. They also use logarithms of gaps
to step up to quadruples on a sparse set of integers. In~\eqref{eq:color}
the two labels are the dyadic logarithms, rounded down, of the
smaller gap and the full span on the entire interval $[2^M]$.
The coloring in (1) also fits the pair-construction framework of
Conlon, Fox, Gunby, He, Mubayi, Suk and Verstra\"ete~\cite[Section~4.1]{CFGHMSV},
with a multicolor codomain: use the exact integer distance as the
pair label, so that the labels of the three pairs are \(u,v,u+v\).
This comparison alone gives no logarithmic bound on the number of
labels used by this choice.

We make no novelty claim for this combination or its consequence.

\section*{Statement on AI assistance and contributions}
This note arose from a conversation between the author and OpenAI's
Codex assistant. The author initiated the question about
translation-invariant triple colorings, proposed restricting
monochromatic sets by the strong spacing condition above, and observed
that distinguishing the two directions should give a four-color
double-exponential lower bound. The author also directed the comparison
with classical stepping-up and the investigation of prior literature.

The AI assistant developed the explicit logarithmic-gap coloring,
worked out and checked the proof and its exact parameters, searched for
related literature, and drafted the exposition and \LaTeX{} source.
The AI assistance therefore included mathematical construction and
proof development, as well as writing. The author has checked and
understood the argument and takes responsibility for the final content.

\end{document}